\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1.04in,vmargin=0.91in]{geometry}
\usepackage{float,graphicx,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{navyink}{HTML}{173948}
\newcommand{\plate}[2]{\includegraphics[width=#1\linewidth]{figures/#2.pdf}}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Flat Fourier intensity and a quartic projection bound for lattice Lie brackets},pdfauthor={Mark Gladden - Astra models},pdfsubject={Lattice Lie algebras with positive invariant metric}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\kb}{\mathfrak{k}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Frob}{\mathrm{F}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\br}[2]{\langle #1,#2\rangle}
\newcommand{\ie}{i}

\title{\color{navyink}Flat Fourier intensity and a quartic projection bound\\for lattice Lie brackets}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study bounded translation-equivariant Lie brackets on a real lattice with finitely many components per site, a positive invariant site metric, and compact adjoint operators for single-site inputs. We show that an orthogonal transformation commuting with translations takes every such bracket to a pointwise compact Lie bracket. The Frobenius norm of the full Fourier tensor and the singular values of each one-leg flattening are constant almost everywhere. For a continuous symbol, a zero of the full tensor at any momentum pair forces the entire bracket to vanish. A scalar projection behaves differently. If the chosen scalar direction commutes at zero momentum with every uniform direction and the continuous symbol is twice continuously differentiable there, its projected self-interaction vanishes to at least fourth order. The scalar sector need not be closed. An explicit finite-range bracket on four components attains fourth order. The proof combines the Hilbert--Lie decomposition with a count of free translation orbits and a cancellation in the alternating uniform tensor.
\end{abstract}

\section{A full bracket and a single measured component}
Consider the two-dimensional vorticity symbol $p_1q_2-p_2q_1$ near zero momentum. A lattice model might keep one scalar variable for vorticity and add a few other channels so that its bracket satisfies Jacobi. A first test is whether the coupling of \emph{all} the channels can vanish at zero and recover a nonzero derivative coupling away from zero. A different test is whether the same scalar component, used for the inputs and the output, can have a quadratic coupling even if the other components interact at zero. The distinction matters: for the onsite cross product on three spins, the full structure tensor never vanishes, although every coupling from two identical spin directions vanishes.

We impose the usual positive inner product on the entire field, not just on the distinguished component, and require it to be invariant for the bracket. In Lie--Poisson language the corresponding quadratic norm on the dual is then a Casimir. This asks for more than conservation of a quadratic quantity under one Hamiltonian. Our locality assumption tests the bracket against a single lattice impulse: its action on the other input must be a compact linear operator. Every finite stencil satisfies this test, but so do some kernels that are not absolutely summable.

Two different obstructions result. First, for a continuous symbol, a nonzero full bracket has the same total squared coupling at zero momenta as at every other pair. Its tensor may rotate with momentum, but it cannot change its length. Second, a uniform scalar direction that commutes with all uniform fields lies in the center at zero. Its three appearances in a scalar self-interaction must each acquire a noncentral component at a nearby momentum. This accounts for three powers of small momentum. Reality and metric invariance cancel the possible cubic term. The surviving fourth-order term need not vanish.

The underlying abstract Lie structure is classical. We use Schue's decomposition and classification of Hilbert--Lie algebras in the form of Neeb's Theorem~1.3~\cite{neeb}. De Sole, Kac, Valeri and Wakimoto proved rank-one triviality for multiplicative Lie conformal algebras in one shift~\cite[Rem.~2.8]{dsk}; the local lattice correspondence is explicit in~\cite[Prop.~2.19]{local}. For a scalar finite stencil in higher dimensions, restrict the Laurent symbol to $p=t n$, $q=s n$, with $n\in\Z^d$ separating the finitely many offsets by their dot products. Specialization preserves Jacobi and distinguishes the monomials, so the one-shift result suffices. We claim no new scalar finite-stencil obstruction. The same remark credits Zelmanov with the current-algebra classification for simple finite-rank algebras over the one-shift Laurent ring; it does not assert an isometric normal form for the Hilbert completion. Kato, Sakamoto and So obtained a different restriction on lattice products by imposing a Leibniz rule for a separate difference operator~\cite{kato}; we do not assume such an operator. Here the question is what the positive metric, compactness, and translations imply for the Fourier tensor of a possibly nonsimple bracket.

Section~\ref{sec:class} proves the lattice normal form. Section~\ref{sec:int} derives the full-tensor obstruction and a quantitative approximation bound. Section~\ref{sec:soft} identifies the momentum-dependent noncentral channels and proves the quartic result. Section~\ref{sec:ex} constructs a sharp example and gives controls for the assumptions.

\section{Normal form from compact point responses}\label{sec:class}
Fix $d,m\geq1$, and put $H=\ell^2(\Z^d;\R^m)$. Its inner product is $\br{f}{g}=\sum_x f_x^{\mathsf T}g_x$. We write $(T_n f)_x=f_{x-n}$. Let $B:H\times H\to H$ be real, bilinear and bounded. Throughout we assume, for $f,g,h\in H$ and $n\in\Z^d$,
\begin{align}
 B(f,g)&=-B(g,f),&
 B(B(f,g),h)+B(B(g,h),f)+B(B(h,f),g)&=0,\nonumber\\
 \br{B(f,g)}{h}&=\br{f}{B(g,h)},&
 B(T_nf,T_ng)&=T_n B(f,g).
 \label{eq:hyp}
\end{align}
The site impulses are $\delta_x e_\beta$. Translation equivariance determines the coefficients $c^\alpha_{\beta\gamma}(a,b)=B(\delta_a e_\beta,\delta_b e_\gamma)_0^\alpha$ and, on finitely supported inputs, gives
\begin{equation}\label{eq:c}
 B(f,g)_x^\alpha=\sum_{a,b,\beta,\gamma}
 c^\alpha_{\beta\gamma}(a,b) f_{x+a}^\beta g_{x+b}^\gamma .
\end{equation}
For $p\in\T^d=(\R/2\pi\Z)^d$ we use $\widehat f(p)=\sum_x f_x e^{-\ie x\cdot p}$ and normalized Haar measure. A symbol $F(p,q)$ is complex bilinear in two vector arguments; the output has momentum $p+q$. By saying that $B$ has bounded measurable symbol $F$ we mean that on the complexification, for almost every output momentum $k$,
\begin{equation}\label{eq:mult}
 \widehat{B(f,g)}(k)=\int_{\T^d}F(p,k-p)\bigl(\widehat f(p),\widehat g(k-p)\bigr)\,dp ,
 \qquad F\in L^\infty(\T^{2d}).
\end{equation}
The coefficient dimensions are fixed, so the choice of tensor norm in this definition does not matter. The operator is bounded: if the bilinear norm of $F$ is at most $M$, Young's inequality bounds the right-hand side in $L^2$ by $M\norm{\widehat f}_2\norm{\widehat g}_1\le M\norm{f}_2\norm{g}_2$. Reality is the condition $F(-p,-q)=\overline{F(p,q)}$ almost everywhere.

\enlargethispage{1.1\baselineskip}\begin{theorem}[Lattice normal form]\label{thm:nf}
Under \eqref{eq:hyp}, the following are equivalent:
\begin{enumerate}
\item Every point response $\ad_{\delta_0e_\beta}:g\mapsto B(\delta_0e_\beta,g)$ is compact on $H$.
\item The array in \eqref{eq:c} is square summable over both offsets and all indices.
\item $B$ has a bounded measurable symbol in the sense of \eqref{eq:mult}.
\item There exist an $m$-dimensional real Lie algebra $\kb$ of compact type with a positive invariant metric and a real orthogonal map $U$ commuting with every translation such that
\[
  B(f,g)=U^{-1}[Uf,Ug]_{\rm site},\qquad
  [u,v]_{\rm site}(x)=b(u_x,v_x).
\]
Here $b$ is the bracket on $\kb$ in an orthonormal basis. An abelian summand and independent invariant metric scalings on the simple summands are allowed.
\end{enumerate}
The transforming map need not be a finite stencil, or even have a continuous Fourier representative.
\end{theorem}

\begin{proof}
Assume~1. By covariance $\ad_{T_nf}=T_n\ad_f T_n^{-1}$, so the adjoint of any finitely supported field is compact. The bound $\norm{\ad_f-\ad_g}_{\rm op}\leq \norm{B}\norm{f-g}_2$ and norm closure of the compact operators give compactness for every $f$. Invariance and antisymmetry make each $\ad_f$ skew-adjoint. Thus $H$ is a real Hilbert--Lie algebra with invariant Hilbert inner product.

Schue's theorem~\cite[Thm.~1.3]{neeb} splits $H$ orthogonally as its center and a Hilbert direct sum of closed simple ideals. Any infinite-dimensional simple summand is isomorphic to the skew-adjoint Hilbert--Schmidt operators on an infinite-dimensional real, complex or quaternionic Hilbert space. None can occur here. In each model take real matrix units and put $X=E_{12}-E_{21}$ and $Y_j=(E_{1j}-E_{j1})/\sqrt{2}$ for $j\geq3$. The $Y_j$ are orthonormal for the standard normalization. Their commutators with $X$ are $-(E_{2j}-E_{j2})/\sqrt{2}$, another orthonormal sequence. The restricted $\ad_X$ is not compact, a property unaffected by rescaling the metric or conjugation by a Hilbert--Lie isomorphism. Every simple summand is therefore a finite-dimensional compact simple Lie algebra.

The simple summands are intrinsic. If $J$ is a nonabelian simple ideal, its nonzero projection to a listed summand $I$ acts nontrivially on $I$, which has trivial center. Then $[J,I]\subseteq J\cap I$ is nonzero, so simplicity gives $J=I$. A nonabelian simple ideal cannot have all projections to simple factors zero. In particular, each $T_n$, being an isometric Lie automorphism, permutes the summands. If $T_nI=I$ with $n\ne 0$, its restriction to the nonzero finite-dimensional complexification of $I$ has an eigenvector. No such eigenvector exists in $H_\C$: its pointwise length would be constant along each infinite sequence $x+\Z n$, incompatible with square summability unless the vector vanishes. Thus the translation orbit of every summand is free.

Choose one ideal $I_j$ from each orbit and an orthonormal real basis of each $I_j$. Denote the collected vectors by $w_\alpha$. The translates of the basis vectors are orthonormal in $H$ since distinct summands are orthogonal:
\[
 \br{T_nw_\alpha}{w_\beta}=\mathbf{1}_{n=0}\,\delta_{\alpha\beta}.
\]
The Fourier coefficients of the $L^1$ function $\widehat w_\alpha(p)^* \widehat w_\beta(p)$ are thus those of the constant $\delta_{\alpha\beta}$. Uniqueness gives orthonormal columns almost everywhere. Any finite choice of columns has at most $m$ elements, so there are only finitely many, say $D=\sum_j\dim I_j\leq m$. Full orbits of these columns span the noncentral part. Indeed the scalar trigonometric polynomials, corresponding to finite combinations of translates, are dense in each coefficient $L^2(\T^d)$.

Complete the columns pointwise to a measurable unitary $W(p)$. For example one may append the coordinate vectors in a fixed order and apply Gram--Schmidt wherever the next residual is nonzero. This uses only measurable operations. Since the original columns have $\widehat w_\alpha(-p)=\overline{\widehat w_\alpha(p)}$, conjugation carries each choice of nonzero residual to the same choice at $-p$. This gives $W(-p)=\overline{W(p)}$ almost everywhere. The extra columns span the orthogonal complement of all the translated ideals, hence the center. Multiplication by $W$ in Fourier coordinates is a real translation-equivariant isometry from the lattice with fiber $\bigoplus_j I_j\oplus\R^{m-D}$ onto $H$. On each translate of $I_j$ it preserves the bracket by covariance. Different ideals commute, as brackets lie in their intersection, and all extra channels are central. This proves the bracket identity on finitely supported coordinate inputs and then by continuity. The pointwise product bracket is itself bounded since $\ell^2$ embeds in $\ell^\infty$. Taking $U=W^*$ in Fourier coordinates proves~4.

Any orthogonal operator commuting with translations acts in Fourier space by a measurable unitary matrix $U(p)$ almost everywhere. To see this without additional regularity, its action on the coordinate impulses supplies columns as above. Commutation with translates determines its action on trigonometric polynomials, and unitarity gives orthonormal columns by Fourier uniqueness. In the normal form, taking Fourier transforms now gives
\begin{equation}\label{eq:three}
 F(p,q)(v,w)=U(p+q)^* b\bigl(U(p)v,U(q)w\bigr),
\end{equation}
with $b$ extended complex bilinearly. The finite tensor on the right is essentially bounded. This proves $4\Rightarrow3$. A bounded symbol is square integrable on the compact momentum torus. Take $f=\delta_a e_\beta$, $g=\delta_b e_\gamma$ and recover the output at site zero by integration over $k$. Changing variables from $(p,k)$ to $(p,q)=(p,k-p)$ gives
\[
 c^\alpha_{\beta\gamma}(a,b)=\int_{\T^{2d}}F^\alpha_{\beta\gamma}(p,q)
                  e^{-\ie(a\cdot p+b\cdot q)}\,dp\,dq .
\]
Thus a bounded symbol is unique up to null sets, and Parseval proves $3\Rightarrow2$. Finally the matrix entries of the $\beta$th point response are $c^\alpha_{\beta\gamma}(-x,y-x)$. Since $(x,y)\mapsto(-x,y-x)$ is bijective,
\[
 \norm{\ad_{\delta_0 e_\beta}}_{\HS}^{\,2}
   =\sum_{a,b,\alpha,\gamma}|c^\alpha_{\beta\gamma}(a,b)|^2 .
\]
This proves $2\Rightarrow1$ and completes the equivalences.
\end{proof}

The bounded bilinear extension in this theorem is a hypothesis. Square summability of an otherwise arbitrary coefficient array is not asserted to provide it. Conversely, if one starts with a bounded measurable tensor, the real, alternating, cyclic and Jacobi identities almost everywhere in the corresponding momentum variables imply \eqref{eq:hyp} by \eqref{eq:mult}, Fubini and density. This does not permit substitution of special momenta in an almost-everywhere identity. Whenever point values are used below they are values of a continuous representative.

The result leaves no nonabelian bracket for $m=1,2$, because every nonabelian compact simple Lie algebra has dimension at least three. If $m=3$, a nonzero bracket is an orthogonal transform of a scaled onsite cross product. In fact in three real dimensions the invariant trilinear form associated to $b$ is a multiple of an oriented volume form; in dimensions one and two it is zero. These statements concern the full algebra, not a scalar observable inside a larger one.

\section{Intensity, approximation and the continuum test}\label{sec:int}
Let $F^\alpha_{\beta\gamma}(p,q)$ be the components of the symbol. Write
\[
  \norm{F(p,q)}_\Frob^2=\sum_{\alpha,\beta,\gamma}|F^\alpha_{\beta\gamma}(p,q)|^2,
  \qquad C=\norm{b}_\Frob .
\]
\begin{corollary}\label{cor:flat}
Under the equivalent conditions of Theorem~\ref{thm:nf}, $\norm{F(p,q)}_\Frob=C$ almost everywhere. A continuous representative has norm $C$ everywhere. If such a representative vanishes as a full tensor at even one pair of momenta then $B=0$.
\end{corollary}
\begin{proof}
Each of the three frame changes in \eqref{eq:three} acts unitarily on a separate tensor leg (Figure~\ref{fig:nf}). Taking the Hilbert norm in the threefold tensor product therefore preserves $\norm b_\Frob$. Continuity extends the identity from a full measure set, which is dense, to every pair. A single full-tensor zero forces $C=0$ and hence $b=0$.
\end{proof}

\begin{figure}[!ht]
\centering
\plate{.96}{normal-form}
\caption{Three unitary frame changes around one fixed onsite bracket. The diagram represents \eqref{eq:three} almost everywhere; the individual frames need not be continuous. All three tensor legs preserve length, although a particular measured component need not.}
\label{fig:nf}
\end{figure}

For a continuous symbol the condition $F(0,0)=0$ means that \emph{all} pairs of uniform components commute with each other. It does not say that each uniform direction commutes with every Fourier mode. Uniform fields themselves do not belong to $H$ on the infinite lattice; this terminology always refers to the zero-momentum value of the continuous symbol. Nor does antisymmetry force $F(p,p)$ to vanish as a vector-valued bilinear map: it forces it to vanish on equal vector inputs.

Let $S$ be any nonempty set of momentum pairs and $D_{\rm tar}(p,q)$ any full target tensor with bounded norm there. By the reverse triangle inequality, a continuous symbol in this class approximates it only with error
\begin{equation}\label{eq:approx}
 \sup_S\norm{F-D_{\rm tar}}_\Frob
 \ \geq\ \tfrac12\left(\sup_S\norm{D_{\rm tar}}_\Frob-\inf_S\norm{D_{\rm tar}}_\Frob\right).
\end{equation}
Indeed both extremes are within the uniform error of the same number $C$. A target taking norm zero and norm $A>0$ on $S$ gives the explicit lower bound $A/2$. The argument does not construct a bracket achieving the bound.

For a family of continuous symbols $F_h$ on a lattice of spacing $h$ with fixed fiber dimension, the length of $a_h F_h(hk,h\ell)$ is $|a_h| C_h$ for every pair of physical frequencies $k,\ell$, whatever the real scale factors $a_h$. If these tensors converge pointwise on a common set, comparison with any one pair shows that the limiting norm is the same at every pair in the set. A limit that vanishes at $(0,0)$ therefore cannot be nonzero elsewhere on that set. No fixed bound on stencil radius is being used. The comparison is of complete tensors in fixed orthonormal coordinates, not of selected entries or of the action on a chosen Hamiltonian.

\section{The noncentral channels and the first possible scalar jet}\label{sec:soft}
For the onsite tensor define the positive semidefinite Gram matrix $K$ by
\[
 K_{\beta\beta'}=\sum_{\alpha,\gamma}
 \overline{b^\alpha_{\beta\gamma}}b^\alpha_{\beta'\gamma}.
\]
Its kernel is the center of $\kb_\C$, since $v^*Kv=\sum_\gamma\norm{b(v,e_\gamma)}^2$. Its rank is $D$, the dimension of the semisimple part. The associated real three-form $u^{\mathsf T}b(v,w)$ is alternating by invariance. Thus the two input Gram matrices and the output Gram matrix of $b$ all equal $K$ in these coordinates.

\begin{proposition}[Separate Gram matrices]\label{prop:gram}
For a continuous $F$ satisfying Theorem~\ref{thm:nf} there is a continuous Hermitian matrix $A(p)$, with the eigenvalues of $K$, such that the left, right and output Gram matrices of $F(p,q)$ are $A(p), A(q)$ and $A(p+q)$, respectively. The orthogonal projection $P(p)$ onto $\operatorname{im} A(p)$ satisfies
\begin{equation}\label{eq:support}
 F(p,q)(v,w)=P(p+q)F(p,q)\bigl(P(p)v,P(q)w\bigr).
\end{equation}
If $F$ is $C^j$ near $(0,0)$ then $P$ is $C^j$ near zero.
\end{proposition}
\begin{proof}
For fixed $(p,q)$, view the left flattening as the matrix that sends $v$ to the list $(F(p,q)(v,e_\gamma))_{\gamma}$. Its input Gram has entries $\sum_{\alpha,\gamma}\overline{F^\alpha_{\beta\gamma}}F^\alpha_{\beta'\gamma}$; use the analogous convention for the right input. In \eqref{eq:three}, summing cancels the other two unitaries, leaving $U(p)^* K U(p)$ on the left and $U(q)^* K U(q)$ on the right. For the output, use $F_{\rm out}F_{\rm out}^*$ with $F_{\rm out}:\C^m\otimes\C^m\to\C^m$, obtaining $U(p+q)^* K U(p+q)$.

These identities are only almost everywhere: one cannot set $q=0$ in the formula for $U$. Instead integrate the continuous left Gram over $q$ to obtain a continuous $A(p)$ equal to $U(p)^*KU(p)$ almost everywhere. Its characteristic polynomial equals that of $K$ everywhere by continuity. Pulling a null set back under $(p,q)\mapsto p+q$ gives a null set by Haar invariance and Fubini. Thus all three Grams agree with $A(p),A(q),A(p+q)$ almost everywhere, and hence everywhere by continuity. Now evaluating the left Gram at $(p,0)$ proves the local regularity of $A$.

For the distinct positive eigenvalues $\lambda_j$ of $K$ we have the polynomial formula
\[
 P(p)=I-\prod_j \bigl(I-A(p)/\lambda_j\bigr),
\]
with $P=0$ if the list is empty. This proves regularity for $P$ without choosing smooth eigenvectors. An input in the kernel of its Gram gives zero for every choice of the other input, because its contracted squared norm is zero. The range of the output flattening is the image of its Gram matrix. These facts give \eqref{eq:support}.
\end{proof}
Thus the singular values of each one-leg flattening of $F$ are fixed, even though the corresponding singular subspaces can vary with momentum. If $r$ independent real uniform directions $e_j$ satisfy $F(0,0)(e_j,v)=0$ for every $v$, then $e_j\in\ker A(0)$. They consequently satisfy $F(0,q)(e_j,v)=0$ for every $q,v$. A nonzero bracket requires $D\geq 3$, so $m\geq r+3$. In particular, one central uniform scalar and a nonzero algebra require at least four total channels.

\begin{theorem}[Unreduced scalar self-interaction]\label{thm:soft}
Suppose $F$ satisfies Proposition~\ref{prop:gram}. Choose a real unit vector $e$ with $F(0,0)(e,v)=0$ for every $v$. Consider the scalar symbol $f_e(p,q)=e^*F(p,q)(e,e)$ with no assumption that the span of $e$ is closed under the bracket. If $F$ is $C^1$ near $(0,0)$, then for $p,q$ near zero,
\[
 |f_e(p,q)|\le C L^3 |p+q|\,|p|\,|q|,
\]
where $L$ is a local Lipschitz bound for $p\mapsto P(p)e$. If $F$ is $C^2$ there, then
\begin{equation}\label{eq:quartic}
 f_e(p,q)=O\bigl((|p|+|q|)^4\bigr).
\end{equation}
\end{theorem}
\begin{proof}
Write $u(p)=P(p)e$. By the support identity,
\[
 f_e(p,q)=u(p+q)^*F(p,q)\bigl(u(p),u(q)\bigr).
\]
The bilinear operator norm is at most the Frobenius norm, so the modulus is bounded by $C\norm{u(p+q)}\norm{u(p)}\norm{u(q)}$. Since $u(0)=0$, the $C^1$ estimate follows in local coordinates on the torus.

For the second estimate put $\rho=|p|+|q|$. The expansion $u(t)=Mt+O(|t|^2)$ holds for real vectors $t$ near zero, where $M=Du(0)$. We also have $F(p,q)=F(0,0)+O(\rho)$. Replacing one of the three factors $u$ by a second-order remainder or $F$ by its first-order remainder costs $O(\rho^4)$. The only candidate term at degree three is
\[
   \bigl(M(p+q)\bigr)^*F(0,0)(Mp,Mq).
\]
Reality implies $P(-t)=\overline{P(t)}$ from the Gram and projector formulas. Since $e$ is real, $M$ has purely imaginary entries and the star on its value equals minus the transpose. At zero the tensor $a^{\mathsf T}F(0,0)(b,c)$ is fully alternating on the complexification. Indeed antisymmetry exchanges $b,c$, and metric invariance gives the cyclic identity
\[
 F^\alpha_{\beta\gamma}(p,q)=F^\beta_{\gamma\alpha}(q,-p-q).
\]
Pair the bracket with a third input using the complex \emph{bilinear} extension of the real inner product. The three Fourier arguments are $p,q,-p-q$; cycling them in \eqref{eq:hyp} preserves Haar measure. Testing the third Fourier input with a constant coordinate vector and the first two with separate characters gives equality of all Fourier coefficients in $(p,q)$. Continuity upgrades the resulting almost-everywhere identity to a pointwise one. Reality also makes $F(0,0)$ real. Since $M(p+q)=Mp+Mq$, the proposed cubic term evaluates the alternating tensor on three dependent arguments. It vanishes. This argument uses second derivatives of the projector, not a third derivative of the symbol, and proves \eqref{eq:quartic}.
\end{proof}

This is a fixed-mesh small-momentum estimate, not a bound uniform over all choices of bracket. For example the first estimate implies $h^{-2} f_{e,h}(hk,h\ell)\to0$ if $h C_h L_h^3\to0$ and the points tested lie in the respective Lipschitz neighborhoods. Without such control the projector may vary on a shrinking momentum scale. No conclusion here rules out nonlinear readouts, constraint reduction, or effective dynamics involving the auxiliary channels.

\section{Sharpness and controls}\label{sec:ex}
\subsection{A finite stencil with a nonzero quartic coefficient}
Use $\R^4$ with coordinates $0,1,2,3$. Take $\kb=\R\oplus\mathfrak{su}(2)$, where the first coordinate is central and the bracket on the last three is a cross product. For $i\ne j$, let $R_{ij}(t)$ be the identity off the $(i,j)$ plane with block
\[
 \begin{pmatrix}\cos t&\ie\sin t\\ \ie\sin t&\cos t\end{pmatrix}.
\]
For $p=(x,y)$ use the ordered product
\[
 U(p)=R_{12}(x)R_{01}(x)R_{02}(y)R_{03}(x+y).
\]
It is a unitary Laurent-polynomial matrix with $U(-p)=\overline{U(p)}$ and $U(0)=I$. Formula~\eqref{eq:three} gives an exact finite-stencil real Lie bracket with positive invariant metric. Its uniform scalar $e=e_0$ is central. Its three one-leg Gram spectra, counting multiplicity, are $\{0,2,2,2\}$, while its scalar self-interaction is not identically zero.

Here is the coefficient explicitly. Write $s(p)$ for the spin part (last three entries) of $U(p)e_0$. For real $t$ near zero multiplication of the four plane blocks gives
\[
 s(tp)=\ie t\,a(p)+t^2 d(p)+O(t^3),\qquad
 a(p)=(x,y,x+y),\quad d(p)=(-xy,-x^2,0).
\]
One can see the two real second-order terms directly: before the leftmost block $R_{12}$ the spin coordinates have only their linear imaginary terms to this order; $R_{12}(tx)$ adds $-t^2xy$ and $-t^2x^2$ in the first two coordinates. With $q=(z,w)$ and $k=p+q$, the scalar vertex is $s(tk)^*\bigl(s(tp)\mathbin{\times}s(tq)\bigr)$. Its cubic coefficient vanishes by the linear dependence of $a(k),a(p),a(q)$. The coefficient of $t^4$ is
\begin{align*}
 &a(k)\cdot\{a(p)\times d(q)+d(p)\times a(q)\}-d(k)\cdot\{a(p)\times a(q)\}\\
 &\hspace{1.5em}=-(wx-yz)\bigl(wx+2wz+2x^2+2xy+2xz+yz+2z^2\bigr).
\end{align*}
In particular at $p=(7/10,-1/5)$ and $q=(3/10,4/5)$ the coefficient is exactly $-1767/1250$. This proves that the order in \eqref{eq:quartic} is attained and that the dimension bound for one central uniform scalar is attained as well. Figure~\ref{fig:scale} plots the magnitude of this vertex. At $t=1/32$, $|f|/t^2=0.00137809$ and $|f|/t^4=1.41117$ to the precision shown.

\begin{figure}[!ht]
\centering
\plate{.97}{scalar-scaling}
\caption{Two normalizations of $f=f_{e_0}(tp,tq)$ for the rational directions above. Halving $t$ from left to right sends the quadratic ratio to zero and the quartic ratio to $1767/1250$ (dashed). Markers are direct matrix evaluations; the limits follow from the expansion, not a fit.}
\label{fig:scale}
\end{figure}

\subsection{Local and discontinuous transformations of the same bracket}
On three channels, start with the standard cross product and put
\[
 Q=I-\tfrac29 vv^{\mathsf T},\quad v=(1,2,2)^{\mathsf T},
 \qquad U(p)=Q\operatorname{diag}(1,e^{\ie p},e^{-\ie p})Q^{\mathsf T}
 \quad (p\in\T).
\]
Here $Q$ is a real orthogonal reflection. In \eqref{eq:three}, every frequency offset is a difference of two members of $\{0,1,-1\}$, so the bracket has radius at most two. The rational coefficients of its finite Laurent expansion have exactly 162 nonzero component/offset entries and attain radius two. Figure~\ref{fig:stencil} resolves the offset support and one signed component. Collecting powers in the Jacobi expression gives zero in all $3^4=81$ choices of output and three input components. These finite checks illustrate the construction; Jacobi and metric invariance already follow by isometric conjugation. Since the cross product has six unit-magnitude structure constants, the squared Frobenius norm is exactly six everywhere, including $(0,0)$.

\begin{figure}[!ht]
\centering
\plate{.97}{stencil-support}
\caption{Exact radius-two stencil in the three-channel conjugated cross product. Offsets $a,b$ index the two inputs in \eqref{eq:c}. At each of the six occupied pairs, all $27$ component triples contribute (left). The right panel gives integer numerators of one component in units of $1/729$. Unmarked cells are exactly zero. The example has offsite coefficients but constant total Fourier intensity.}
\label{fig:stencil}
\end{figure}

For a different example take the same cross product and $U(p)=s(p)I$ with $s(p)=\operatorname{sign}(\cos p)$ and even choices of unit sign at its jumps. The symbol is $s(p+q)s(p)s(q)b$. Its intensity is still six and conjugation still gives Jacobi. For a generic fixed small nonzero $q$, across $p=\pi/2$ the first argument's sign changes while the other two signs stay fixed. This sign difference holds on adjacent open sets in the two-variable torus. The symbol therefore has no continuous representative, and its coefficient array cannot be absolutely summable. It is nevertheless square summable by Parseval. Compact point responses therefore need not have absolutely summable coefficients.

\par\begin{samepage}\paragraph{Scope.}
These restrictions distinguish an algebra from one of its evolutions. A derivative-containing Hamiltonian acting through an onsite spin bracket can produce spatial derivatives without any derivative zero of the full bracket. An indefinite metric, a scalar norm that is not a positive invariant metric on all channels, or a constrained reduction need not satisfy the hypotheses. A finite periodic lattice is not the representation of translations used in the proof: a nonzero shift there can stabilize a finite-dimensional ideal. The infinite-lattice conclusion is not an impossibility statement for finite-dimensional hydrodynamic truncations.

\end{samepage}
\noindent\textbf{Related work.} Salo and T\"orm\"a~\cite[Thm.~9]{st} recode finite-field Lie subshifts with dense homoclinic points under virtually polycyclic groups to cellwise operations. Their finite-ideal argument~\cite[Lem.~5, Prop.~6]{st} puts each impulse of a real finite stencil in a finite-dimensional ideal; their Proposition~11 conjugates a cellwise bracket by a component shift. Our conjugacy is orthogonal on real $\ell^2$ of unchanged multiplicity, even for infinite-range brackets. The cubic cancellation parallels that for alternating gradient minors~\cite[\S4]{bco}.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}